\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,xcolor,hyperref}
\definecolor{link}{RGB}{0,0,145}
\hypersetup{hypertexnames=false,unicode=true,colorlinks=true,allcolors=link,
 pdfauthor={Zhongshu Li},pdftitle={A Submetrizable Para-Lindelöf Dowker Space},
 pdfsubject={Set-theoretic topology},pdfkeywords={Dowker space, para-Lindelöf, submetrizability, countable paracompactness, ZFC},pdflang={en},
 bookmarksopen=true,bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{defn}[theorem]{Definition}
\newcommand{\Hd}[1]{\par\medskip\noindent\textbf{#1}\quad}
\newcommand{\R}{\mathbb R}\newcommand{\N}{\mathbb N}\newcommand{\Q}{\mathbb Q}
\newcommand{\Om}{\mathcal O}
\newcommand{\U}{\mathcal U}\newcommand{\B}{\mathcal B}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\refn}[1]{\unskip\nobreak\hspace{.06em}\textsuperscript{\normalfont\scriptsize\hyperlink{ref#1}{[#1]}}}
\newcommand{\first}[1]{\hypertarget{cite#1}{}\refn{#1}}
\newcommand{\rootURL}{https://github.com/CARL-JOSEPH-LEE/dowker-spaces}
\newcommand{\proofCommit}{90450c46ea960b17e85f564ebf727fd0f4b87ae4}
\newcommand{\revURL}{\rootURL/blob/\proofCommit}
\newcommand{\wat}[2]{\href{https://staff.fnwi.uva.nl/j.vanmill/papers/papers1990/opit.pdf\#page=#1}{#2}}
\newcommand{\stage}{T^*}

\begin{document}
\pdfbookmark[0]{A Submetrizable Para-Lindelöf Dowker Space}{title}
\begin{center}
\vspace*{9pt}
{\fontsize{18}{22}\selectfont A Submetrizable Para-Lindelöf Dowker Space\par}
\vspace{10pt}
{\large\hypersetup{urlcolor=black}\href{https://orcid.org/0009-0000-8241-0182}{Zhongshu Li}\par}
\vspace{2pt}
{\normalsize\hypersetup{urlcolor=black}\href{https://www.goldbach.tech/}{Our Goldbach Community}\par}
\end{center}
\vspace{3pt}
\begin{abstract}
We construct in ZFC a para-Lindelöf Dowker space of cardinality continuum that admits a continuous injection into the real line. This gives affirmative answers to Problems~492 and~502 of \emph{Open Problems in Topology II} and a counterexample to Watson's Problem~39. Problem~502 is Watson's Problem~40. On each fiber the assignment of countable sets of candidate cover indices is locally constant. A common closed set of positive measure allows us to pass from one level to the next. We formalize the {\hypersetup{urlcolor=black}\href{\revURL/Paper.lean\#L101}{main theorem}} in Lean~4.
\end{abstract}
\tableofcontents

\section{Introduction}
Suppose that every open cover of a space has a locally countable open refinement. Must every \emph{countable} open cover have a locally \emph{finite} open refinement? We give a negative answer even for a normal space whose points are separated by a single continuous real-valued function.

The two properties are \emph{para-Lindelöfness} and \emph{countable paracompactness}, respectively. A family is \emph{locally countable} (respectively, \emph{locally finite}) if every point has a neighborhood meeting at most countably many (respectively, finitely many) members. A refinement of a cover must itself cover the space.

By Dowker's theorem,\first{1} a normal $T_1$ space $X$ is countably paracompact if and only if $X\times[0,1]$ is normal. A normal $T_1$ space that fails to be countably paracompact is called a \emph{Dowker space}. Rudin\first{2} published the first ZFC example in 1971. In 1996 Balogh\first{3} constructed a Dowker space of cardinality continuum in ZFC.

A space is \emph{submetrizable} if it admits a coarser metrizable topology. Under the continuum hypothesis, Juhász, Kunen and Rudin\first{4} constructed a submetrizable Dowker space. Nyikos\first{5} reported that Dennis Burke had found handwritten notes by Balogh suggesting a ZFC construction. Nyikos later showed\first{6} that the proposed cover admits a point-finite open refinement. Szeptycki\first{7} lists the ZFC question in \emph{Open Problems in Topology II} (Chapter~27, Question~6, p.~235, Problem~492).

Navy's example, as Watson\first{8} observed, is para-Lindelöf and countably paracompact but fails to be paracompact. Watson asked whether every regular para-Lindelöf space is countably paracompact (\wat{56}{Problem~39}) and whether there is a para-Lindelöf Dowker space (\wat{57}{Problem~40}). The second question is attributed to Tall and Watson in \emph{Open Problems in Topology II}\refn{7} (Chapter~27, Question~16, p.~237, Problem~502).

\begin{theorem}\label{main}
In ZFC there is a normal $T_1$ space $X$ of cardinality $c=2^{\aleph_0}$ that is para-Lindelöf but not countably paracompact and admits a continuous injection $f:X\to\R$.
\end{theorem}

The metric $d(u,v)=|f(u)-f(v)|$ induces a coarser topology on $X$. This settles Problem~492. The space $X$ is also the example sought in Problem~502. Since every normal $T_1$ space is regular, $X$ also answers Watson's Problem~39 negatively.

The difficulty is to reconcile the two requirements on the same space. Our construction adapts Balogh's levels, finite binary tests and diagonal argument.\refn{3} In Balogh's unpublished proposal, the positive levels form a discrete family of closed sets, which is what allows Nyikos\refn{6} to refine the cover. A continuous injection into $\R$ lets us separate any two points by the preimages of disjoint intervals. We must nevertheless keep each upper point close to sufficiently many lower points. We divide each level into fibers and give them pairwise disjoint sets of real labels, each meeting every Borel subset of $[0,3]$ of positive measure.

A second difficulty arises when a proposed countable set of cover indices works only on an open set $V$. Switching to a different set of indices at the boundary of $V$ may destroy local constancy. Figure~\ref{fig} illustrates the remedy. A fiber $A$ consists of irrationals. If $[r,s]\subseteq V$ has rational endpoints, then $A\cap(r,s)=A\cap[r,s]$. We may thus use one set of indices inside the interval and another outside it. Finitely many such intervals suffice to leave arbitrarily little of $V\cap[0,3]$ uncovered in measure.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1bp}
\begin{picture}(296,65)
\put(0,0){\includegraphics[width=296bp]{intervals.pdf}}
\put(1,44){\makebox(16,10){$V$}}
\put(1,16){\makebox(16,10){$A$}}
\put(90,52){\makebox(12,10){$r$}}
\put(206,52){\makebox(12,10){$s$}}
\put(37,0){\makebox(44,9){$J$}}
\put(132,0){\makebox(44,9){$I$}}
\put(230,0){\makebox(44,9){$J$}}
\end{picture}
\caption{On the fiber $A$ we use $I$ inside $(r,s)$ and $J$ elsewhere. The dashed lines mark rational endpoints. Only a few labels are shown.}\label{fig}
\end{figure}

Section~\ref{data} uses this observation to define the topology. Section~\ref{selection} makes the choices on countably many fibers compatible. In Section~\ref{finish} we bound the total measure discarded by these choices. The remaining common support lets us transfer information about open sets down the levels and prove the failure of countable paracompactness.

\Hd{Formalization.}The \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/18accb1974d4b4b628fffc6ccec0c75bedcc9de1/lean/Conjectures/BookProblems/RealParaDowker.lean\#L1944}{original Lean proof} uses the product criterion. It encodes the finite recursion in Section~\ref{selection} as a \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/18accb1974d4b4b628fffc6ccec0c75bedcc9de1/lean/Conjectures/BookProblems/RealParaDowker.lean\#L590-L615}{strategy} whose move at each stage depends only on the data available at that stage. We checked the proof with Lean 4.36.0 and Mathlib \href{https://github.com/leanprover-community/mathlib4/commit/fc4f59e577feb1a4956671bc04ac18aaaf8cd842}{\texttt{fc4f59e}}. The {\hypersetup{urlcolor=black}\href{\rootURL/tree/\proofCommit}{companion repository}} proves failure of countable paracompactness explicitly in \href{\revURL/Dowker.lean\#L12}{\texttt{Dowker.one\_space}} and provides an \href{\revURL/Audit.lean}{axiom~audit}. Separate formalizations are available for \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4d542efbda4f57df7681d944f3b4efb3dca2df83/lean/Conjectures/BookProblems/BookProblem492.lean\#L867}{Problem~492}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4fb6303173c51ae12dd32bf9784e384e1c661234/lean/Conjectures/BookProblems/BookProblem502.lean\#L1558}{Problem~502} and \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/9b8931ebf112335763e2d93d6c5c29e75d649d73/lean/Conjectures/BookProblems/Watson39.lean\#L269}{Watson's Problem~39}.

\section{Real labels and a topology on levels}\label{data}
Write $\N=\{0,1,\ldots\}$ and take countable to include finite. We first explain how the levels will obstruct countable paracompactness. We shall construct a height function $h:X\to\N$ with closed tails $F_n=\{u:h(u)\ge n\}$ such that every sequence of open sets $(G_n)$ satisfies
\begin{equation}
  F_n\subseteq G_n\quad(n\in\N)
    \quad\Longrightarrow\quad\bigcap_{n\in\N}G_n\ne\varnothing . \label{eq:1}
\end{equation}
In particular, the increasing open cover $U_n=X\setminus F_n$ will have no point-finite open refinement. Indeed, suppose it has such a refinement $\mathcal V$. Choose $r(V)$ with $V\subseteq U_{r(V)}$ for each $V\in\mathcal V$ and put
\[
 G_n=\bigcup\{V\in\mathcal V:r(V)>n\}.
\]
Every $V$ containing a point of $F_n$ has $r(V)>n$, so $F_n\subseteq G_n$. But each point belongs to only finitely many $V$ and hence cannot belong to every $G_n$. This contradicts \eqref{eq:1}. Since local finiteness implies point-finiteness, this cover suffices.

\Hd{Fibers.}Let $I=\R$, $P=I\times\N$, and let $\mu$ denote Lebesgue measure restricted to $[0,3]$. We call $a\in I$ a column and $n\in\N$ a height. At each position $x=(a,n)\in P$ we place a fiber $A_x$ so that for distinct $x,y$ and every Borel set $E$ of positive $\mu$-measure,
\begin{equation}
 A_x\subseteq[0,3]\setminus\Q,\quad A_x\cap A_y=\varnothing,\quad
 A_x\cap E\ne\varnothing . \label{eq:2}
\end{equation}
There are only $c$ Borel subsets of $\R$. We may therefore enumerate all pairs $(x,E)$ with $x\in P$, $E$ Borel and $\mu(E)>0$, using the least ordinal of cardinality $c$ as the index set. For each pair choose a previously unused irrational in $E\cap[0,3]$. The perfect set theorem gives $c$ candidates, and fewer than $c$ points have been used at any stage. Collect the choices for $x$ into $A_x$. This argument does not require $c$ to be regular. Set
\[
 X=\{(x,z):x=(a,n)\in P,\ z\in A_x\},\qquad h(x,z)=n,\qquad f(x,z)=z.
\]
The fibers are nonempty and pairwise disjoint, so $|X|=c$ and $f$ is injective. We measure only Borel sets and impose no measurability assumption on the fibers.

\begin{lemma}[Relatively clopen approximation]\label{patch}
For any open $V\subseteq\R$ and $m\in\N$, there are an open set $U$ and a closed set $F$ such that
\begin{equation}
 U\subseteq F\subseteq V,\qquad F\setminus U\subseteq\Q,\qquad \mu(V\setminus F)\le 2^{-m}.\label{eq:3}
\end{equation}
\end{lemma}
\begin{proof}
By inner regularity choose a compact $K\subseteq V$ with $\mu(V\setminus K)\le 2^{-m}$. Cover $K$ by finitely many open intervals with rational endpoints and closures in $V$. Take $U$ to be their union and $F$ the union of their closures.
\end{proof}

Thus $A_x\cap U=A_x\cap F$ is clopen in $A_x$, as in Figure~\ref{fig}. In passing from $V$ to $U$ we lose only labels in $V\setminus F$.

\Hd{Coding countably many choices.}Let $[P]^{\le\aleph_0}$ denote the family of countable subsets of $P$. We call the elements of $T=\mathcal P(I)$ \emph{tags}. They will index the stages of the construction. We assign data to every column in advance so that we can later prescribe the data at countably many tags simultaneously.

\begin{lemma}[Simultaneous coding]\label{code}
One can assign to each $b\in I$ and $t\in T$ a triple
\[
 u(b,t)=(\sigma(b,t),P_t(b),m_{b,t})\in
 \{*,+,-\}\times[P]^{\le\aleph_0}\times\N^{\N}
\]
so that every assignment of triples to countably many distinct tags is realized by some single column $b$.
\end{lemma}
\begin{proof}
For each pair of distinct tags in the given countable family, choose a real in their symmetric difference. On the countable set $D$ of chosen reals the traces $t\cap D$ are distinct. A code consists of such a $D$ and a countable table mapping traces to prescribed triples, with a fixed default value elsewhere. Since $c^{\aleph_0}=c$, there are at most $c$ codes. Assign a distinct column to each code and define $u(b,t)$ by looking up $t\cap D$ in its table. Fill any unused columns arbitrarily.
\end{proof}

The symbol $\sigma$ controls separation, $P_t(b)$ proposes a set of cover indices, and $m_{b,t}$ controls the measure discarded. Give $T$ a well-order of type $\kappa$, the initial ordinal of cardinality $2^c$. Adjoin a last element $\top$ and write $\stage=T\cup\{\top\}$. The last stage is reserved for the open sets in \eqref{eq:1} and plays no part in the coding.

\Hd{Finite conditions.}Write $O(x)=\{z\in A_x:(x,z)\in O\}$ for the section of $O\subseteq X$ at $x$. In addition to requiring relatively open sections, we must specify which points on the level below a point of $O$ must also belong to $O$. The two points may lie in different columns.

A \emph{test} $p$ assigns to each column $a$ a pair of disjoint open subsets $p_a^+,p_a^-$ of $\R$. There are at most $2^c$ tests, so fix an injection $p\mapsto[p]$ into $T$. Define a new test $dp$ by leaving the pair at $b$ unchanged when $\sigma(b,[p])=*$. If $\sigma(b,[p])$ is a sign $v$, put $(dp)_b^v=\R$ and take the other side to be empty. By inner regularity fix, for each $(p,b)$, a closed $C(p,b)\subseteq p_b^+$ with
\[
 E(p,b)=p_b^+\setminus C(p,b),\qquad \mu(E(p,b))\le 2^{-m_{b,[p]}(0)}.
\]
The sets $E(p,b)$ will exclude a small set of labels in passing between adjacent levels.

\begin{defn}[One step down]\label{step}
Each tag $t$ will carry open sets $H_t(i,x)\subseteq\R$ and countable index sets $R_t(x,z)\subseteq P$. For now suppose the $R_t$ in use have been defined. A condition $g=(L_g,J_g,K_g,A_g)$ consists of four finite sets, respectively of signed tests $(p,v)$, unsigned tests $p$, tags $t$, and pairs $(t,i)\in T\times P$ to be retained. It is \emph{applicable} on an open set $B\subseteq\R$ at column $a$ if $B\subseteq p_a^v$ for every $(p,v)\in L_g$.

Let $x=(a,n+1)$ and $y=(b,n)$. A step from $(x,z)$ to $(y,s)$ satisfies $g$ if
\begin{equation}
\begin{aligned}
 s&\in(dp)_b^v && ((p,v)\in L_g),\\
 s&\notin E(p,b) && (p\in J_g),\\
 R_t(y,s)&\subseteq R_t(x,z) &&(t\in K_g),\\
 \{i\in R_t(x,z):(t,i)\in A_g\}&\subseteq R_t(y,s) &&(t\in K_g).
\end{aligned} \label{eq:4}
\end{equation}
Suppose $z\in B$ and $g$ is applicable there at $a$. For a family $V=(V(y))_{y\in P}$ of subsets of $\R$, we say that $g$ \emph{sends} $(x,z)$ into $V$ on $B$ if, for every $b$, each $s\in A_y\cap B$ satisfying \eqref{eq:4} belongs to $V(y)$. At height zero this holds vacuously. A condition \emph{precedes} $j$ if every tag in $K_g$ is less than $j$. Test codes are unrestricted, since $dp$ and $E$ are fixed in advance.
\end{defn}

The third line of \eqref{eq:4} limits which members of a refinement a neighborhood can meet. The fourth preserves specified indices already present at the upper point, allowing us to make the corresponding members open. Enlarging any of the four finite sets can only restrict the allowed steps.

\Hd{Choosing cover indices.}Consider tables $H:P\times P\to\Om(\R)$, where $\Om(\R)$ denotes the open subsets of $\R$. A table is \emph{admissible at $j$} if $A_x\subseteq H(x,x)$ for every $x$ and the following holds. For every $z\in A_x\cap H(i,x)$ there is an open neighborhood $B$ of $z$ in $\R$ and an applicable condition preceding $j$ that sends $(x,z)$ into $H(i,\cdot)$ on $B$.

List all tables along $T$, repeating each $\kappa$ times. This is possible since $|P|=|\Om(\R)|=c$, $c^c=2^c$ and $|\kappa\times\kappa|=\kappa$. At stage $t$ use the listed table as $H_t$ if it is admissible at $t$. Otherwise use the constant table with value $\R$. Admissibility depends only on earlier index sets. For $x=(a,n)$ put
\[
 V_t(x)=\bigcup_{i\in P_t(a)} H_t(i,x).
\]
Apply Lemma~\ref{patch} to $V_t(x)$ with $m=m_{a,t}(n+1)$ to obtain $U_t(x)$ and $\Phi_t(x)$ in place of $U$ and $F$. Set
\begin{equation}
 R_t(x,z)=
 \begin{cases}P_t(a),&z\in U_t(x),\\ \{x\},&z\notin U_t(x),\end{cases}
 \qquad D_t(x)=V_t(x)\setminus \Phi_t(x).\label{eq:5}
\end{equation}

The map $R_t(x,\cdot)$ is locally constant on $A_x$. Moreover, for each $z\in A_x$ there is an $i\in R_t(x,z)$ with $z\in H_t(i,x)$. Indeed, on $U_t(x)$ this follows from $U_t(x)\subseteq V_t(x)$, and elsewhere we can take $i=x$ by the diagonal condition. Since $\Phi_t(x)\setminus U_t(x)$ contains only rationals, we also have
\begin{equation}
 z\in A_x\cap V_t(x),\quad z\notin D_t(x)\quad\Longrightarrow\quad R_t(x,z)=P_t(a).\label{eq:6}
\end{equation}

\Hd{The topology.}Declare $O\subseteq X$ open if its sections are relatively open in their fibers and, for each $(x,z)\in O$, some applicable condition sends $(x,z)$ into the sections of $O$ on some open neighborhood of $z$ in $\R$. For arbitrary unions we use the witnesses pointwise. For finite intersections we intersect the real neighborhoods and take componentwise unions of the conditions. The empty condition works for $X$, for inverse images of real open sets under $f$, and for every $\{h<n\}$. Thus $f$ is continuous, $X$ is Hausdorff by injectivity, and the tails $F_n$ are closed.

The induced topology on each fiber is its usual subspace topology from $\R$. Indeed, open sets have relatively open sections by definition, and every relatively open subset of a fiber is cut out by some $f^{-1}(B)$ with $B$ open in $\R$.

\begin{prop}\label{para}
Every open cover $\U$ of $X$ has a locally countable open refinement.
\end{prop}
\begin{proof}
Each fiber $A_i$ is second countable and hence Lindelöf. Choose a countable $\U_i\subseteq\U$ covering it, put $O_i=\bigcup\U_i$, and represent the sections by open sets $H(i,x)\subseteq\R$ with $H(i,x)\cap A_x=O_i(x)$. This table is admissible at $\top$. Choose a witnessing condition for each relevant triple $(i,x,z)$. Together their $K_g$ involve at most $c$ tags. By König's theorem $\operatorname{cf}(2^c)>c$, so these tags are bounded in $\kappa$. Since the table occurs $\kappa$ times, it occurs above the bound, where it is already admissible. Hence $H_t=H$ for some $t$.

Write $R(u)=R_t(x,z)$ for $u=(x,z)$ and put
\[
 B_i=O_i\cap\{u:i\in R(u)\},\qquad W_u=\{v:R(v)\subseteq R(u)\}.
\]
Both sets have relatively open sections by local constancy. To witness openness of $B_i$, add $t$ to $K_g$ and $(t,i)$ to $A_g$ in a witness for $O_i$. For $W_u$ it suffices to take $K_g=\{t\}$ with all other components empty. The $B_i$ cover $X$ by the choice of indices. If $v\in W_u\cap B_i$, then $i\in R(v)\subseteq R(u)$. Thus the neighborhood $W_u$ meets at most countably many $B_i$. Replacing each $B_i$ by the countable family of intersections $B_i\cap U$ for $U\in\U_i$ gives the required refinement.
\end{proof}

\begin{prop}\label{normal}
The space $X$ is normal.
\end{prop}
\begin{proof}
Let $H,K$ be disjoint closed subsets of $X$. Fix a height $n$ and write $H_a,K_a$ for their sections at $(a,n)$. Define a test $q$ by $q_a^+=\R\setminus\overline{H_a}$ and $q_a^-=\varnothing$, taking closures in $\R$. The sets $H_a$ and $K_a\cup C(q,a)$ each miss the closure of the other, since the two sections are relatively closed in their common fiber and $C(q,a)$ is closed and contained in $q_a^+$. When both sets are nonempty, separate them by the open sets where the distance to one is strictly smaller than the distance to the other. If either is empty, use $\varnothing$ and $\R$ in the appropriate order. Doing this in each column gives a test $p$ with
\[
 H_a\subseteq p_a^+,\qquad K_a\cup C(q,a)\subseteq p_a^-.
\]

At heights $\ell\le n$, let the sections of $P_n,Q_n$ be the traces on the fibers of the positive and negative sides of $d^{n-\ell}p$, respectively. Above height $n$ take $P_n$ empty and let $Q_n$ agree with $X\setminus H$. The sets are disjoint. At heights $\ell\le n$ the corresponding signed test witnesses openness. Above $n+1$ use openness of $X\setminus H$. At height $n+1$ augment its witness by the unsigned test $q$. A permitted lower label $s$ in column $b$ misses $H_b$. Since $s\in A_{(b,n)}$ and $H_b$ is relatively closed there, $s$ also misses $\overline{H_b}$, so $s\in q_b^+$. It avoids $E(q,b)$ and hence belongs to $C(q,b)\subseteq p_b^-$. This proves openness at the transition.

Now $P_n$ contains $H$ at height $n$, while $Q_n$ contains $K$ at every height at least $n$. Interchanging $H,K$ gives $P'_n,Q'_n$. The desired open neighborhoods of $H,K$ are
\[
 \bigcup_n\Big(P_n\cap\bigcap_{i\le n} Q'_i\Big),\qquad
 \bigcup_n\Big(P'_n\cap\bigcap_{i\le n} Q_i\Big).
\]
Each point of either closed set belongs to the term indexed by its height. An intersection of the left term at $n$ and the right term at $m$ would meet $P_n\cap Q_n$ if $n\le m$, and $P'_m\cap Q'_m$ otherwise. Both are empty.
\end{proof}

\section{Choosing representative columns simultaneously}\label{selection}
Fix open sets $G_N\supseteq F_N$ for $N\in\N$. To prove \eqref{eq:1} we seek one column $b$ in which each $G_N$ contains sufficiently many points below height $N$. We shall pass information down one level at a time. The upper point need not lie in column $b$. We first choose a representative column for each local requirement and only then choose $b$ to receive all these transfers.

Prescribing the candidate set $P_t(b)$ at the lower point does not by itself determine $R_t$. The second case of \eqref{eq:5} may still apply. We prepare each condition so that, outside $D_t$, finitely many earlier constraints suffice to guarantee the desired equality.

\begin{defn}\label{prepared}
Fix $x=(a,n+1)$ and $z\in A_x\cap B$. For a condition $g$ applicable on $B$ at $a$, write
\[
 R_t^a=R_t(x,z),\qquad B_t(a)=\{i\in R_t^a:(t,i)\in A_g\}.
\]
Call $g$ \emph{prepared} at $(x,z)$ on $B$ if the following hold for every $t\in K_g$.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item $R_t(x,\cdot)$ is constant on $A_x\cap B$.
\item Let $y=(b,n)$ and $s\in A_y\cap B$. Suppose $P_t(b)=R_t^a$ and $s\notin D_t(y)$. If the first two lines of \eqref{eq:4} hold and the last two hold for all tags in $K_g$ earlier than $t$, then $R_t(y,s)=R_t^a$.
\end{enumerate}
\end{defn}

\begin{lemma}\label{fill}
Let $x=(a,n+1)$. Suppose an applicable condition preceding $j\in\stage$ sends $(x,z)$ into a given family of sections on a neighborhood of $z$. By shrinking the neighborhood and enlarging the condition we can achieve preparedness while retaining these properties.
\end{lemma}
\begin{proof}
We induct on $j$. For each original $t\in K_g$, choose $i_t\in R_t^a$ with $z\in H_t(i_t,x)$, using the covering property after \eqref{eq:5}. Admissibility of $H_t$ supplies a condition preceding $t$ that sends the point into $H_t(i_t,\cdot)$. Prepare this condition by induction. Combine all the resulting conditions with $g$, intersect their neighborhoods, and shrink once more to ensure local constancy for the finitely many original tags.

For an original tag $t$, the hypotheses of clause~2 of Definition~\ref{prepared} now imply that all constraints added for $i_t$ hold. Thus
\[
 s\in H_t(i_t,y),\qquad i_t\in R_t^a=P_t(b),\qquad s\in V_t(y).
\]
Since $s\notin D_t(y)$, \eqref{eq:6} gives the desired equality. For an added tag the combined condition only strengthens the earlier constraints, so the corresponding prepared condition still gives the conclusion. If $K_g$ was empty there was nothing to do. Each step combines only finitely many finite conditions.
\end{proof}

\Hd{Representative columns.}Fix a countable base $\B$ of nonempty open subsets of $\R$. Write $k=(N,n,B)\in\N^2\times\B$ and $x_a=(a,n+1)$. For $j\in\stage$ define target sections by
\begin{equation}
 V_{j,k,a}(y)=
 \begin{cases}
 H_j(x_a,y),& j\in T,\\
 G_N(y),&j=\top .
 \end{cases}\label{eq:7}
\end{equation}
A column $a$ is \emph{available} for $(j,k)$ if there exist $z_a\in A_{x_a}\cap B$ and a prepared condition $g_a$ preceding $j$ such that $g_a$ is applicable on $B$ at $a$ and sends $(x_a,z_a)$ into the family \eqref{eq:7} on $B$. Fix one such pair for every available triple $(j,k,a)$.

At an ordinary stage every upper label lies in some such basic set $B$ for its own column, by the diagonal condition on $H_j$. At $\top$ the same holds for each upper point of $G_N$. In both cases apply Lemma~\ref{fill} and then shrink the resulting neighborhood to a basic one containing the label.

We suppress the dependence of $x_a,z_a,g_a,R_t^a,B_t(a)$ and $K(a)$ on $j,k$. For each representative $a_i$ the parameters are $j_i,k_i$. With the chosen witnesses put
\[
 K(a)=K_{g_a}\cup\{[p]:(p,v)\in L_{g_a}\}.
\]
Unsigned tests require only that we avoid exceptional sets, so we omit their codes for now. Some tags in $K(a)$ must be shared among representatives. For all others we need the freedom to make independent prescriptions. We want these extra tags to be disjoint across representatives, while the shared index sets satisfy both inclusions in \eqref{eq:4}. The difficulty is that the choice of representatives depends on the shared sets, which must in turn contain indices specified by the representatives.

A requirement is a tuple $q=(j,k,W,H,S)$, where $W$ is any set of columns available for $(j,k)$, and $H\subseteq\{t\in T:t<j\}$ and $S\subseteq T$ are finite. We compare index sets at the tags in $H$. The set $S$ records the tags already accounted for. For each $t\in H$ we want to choose a finite $J$ before fixing the shared set $L_t$, so that the eventual representative $a$ satisfies
\[
 B_t(a)\subseteq J\subseteq L_t\subseteq R_t^a.
\]

\begin{defn}[Feasibility]\label{feasible}
Define feasibility of $q$ recursively on $|H|$. For $H=\varnothing$ require that
\begin{equation}
 \text{for each countable } Z\subseteq T \text{ there is }a\in W
 \text{ with }K(a)\cap Z\subseteq S .\label{eq:8}
\end{equation}
If $H\ne\varnothing$, let $t=\min H$. For every countable $Z\subseteq T$ there must be finite sets $E\subseteq T\setminus Z$ and $J\subseteq P$ such that for every countable $L\subseteq P$ the successor requirement $q'=(j,k,W',H',S')$ is feasible, where
\begin{equation}
 W'=\{a\in W:L\subseteq R_t^a,\ B_t(a)\subseteq J\},\quad
 H'=H\setminus\{t\},\quad S'=S\cup E . \label{eq:9}
\end{equation}
\end{defn}

The order of the choices matters. For example, for countably many feasible requirements with $H=\{t\}$ we may first choose a finite $J$ for each and then take a single countable $L$ containing them all. By \eqref{eq:9} we can still choose representatives from the resulting sets $W'$ using \eqref{eq:8}.

\Hd{Countable closure.}Consider pairs $M=(M_T,M_P)$ with $M_T\subseteq T$ and $M_P\subseteq P$ countable. Order them by componentwise inclusion. A requirement is \emph{internal to $M$} if $j\in M_T\cup\{\top\}$, $H,S\subseteq M_T$ and $W\in M_T$. Here $W$ itself is a tag and may be uncountable. Fix choice functions for the following rules, always making the same choice for the same input.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item For each internal requirement, if the relevant feasibility condition fails, choose a countable $Z$ witnessing failure. Otherwise choose $\varnothing$. Add the elements of $Z$ to $M_T$.
\item For each internal requirement $q$ with $H\ne\varnothing$, let $t=\min H$. For each pair of finite sets $E\subseteq M_T$ and $J\subseteq M_P$, choose a countable $L\subseteq P$ making the successor infeasible if possible, and $\varnothing$ otherwise. Add the elements of $L$ to $M_P$ and the set $W'$ of \eqref{eq:9} as a single tag to $M_T$.
\item For internal $j,H,S$ and any $k$, group available columns by the signs required by $g_a$ on $S$. Each tag has a positive sign, a negative sign or no sign. For each pattern $\eta$ add to $M_T$ the tag
\[
 W_\eta=\{a\text{ available}:g_a\text{ has pattern }\eta\text{ on }S,\ K_{g_a}\cap S\subseteq H\}.
\]
\end{enumerate}

A tag cannot require both signs, since $B$ is nonempty and the two sides of a test are disjoint. Each rule has finitely many inputs from the pair, and there are only countably many $k$. Starting with any countable pair, adjoin the tag $\varnothing$, apply the rules repeatedly, and take the union after $\omega$ steps. This defines a monotone countable closure operator $\cl$. We call its fixed points \emph{closed pairs}.

Fix a countable closed pair $M$. Consider a family $(N_t)_{t\in M_T}$ of countable closed pairs containing $M$, increasing in the well-order of the tags, and put $L_t=(N_t)_P$. The next lemma lets us establish feasibility from a single column before choosing the representative.

\begin{lemma}[Reflection]\label{reflect}
Let $q$ be internal to a countable closed pair $N$, with $H\subseteq M_T$. Then $q$ is feasible if there is a column $b$ such that
\begin{equation}
 b\in W,\quad K(b)\cap N_T\subseteq S,\qquad
 N\subseteq N_t,\quad R_t^b=L_t\quad(t\in H).\label{eq:10}
\end{equation}
\end{lemma}
\begin{proof}
Induct on $|H|$. If $H$ is empty, the $Z$ chosen by rule~1 is contained in $N_T$, so $b\in W$ and $K(b)\cap Z\subseteq S$. This $Z$ cannot witness failure.

Otherwise let $t=\min H$. For the $Z\subseteq N_T$ chosen by rule~1 take
\[
 E=(K(b)\cap(N_t)_T)\setminus S,\qquad J=B_t(b).
\]
By \eqref{eq:10}, $E\cap Z=\varnothing$ and $J\subseteq R_t^b=L_t$. Since $N\subseteq N_t$ and $E,J$ are finite subsets of the respective components of $N_t$, rule~2 applies inside $N_t$. Its chosen $L$ satisfies $L\subseteq L_t$, and $W'\in(N_t)_T$. In particular $b\in W'$. The definition of $E$ and monotonicity of the family imply \eqref{eq:10} for the successor with $N_t$ in place of $N$. This successor is feasible by induction. The choice in rule~2 depends only on $q,E,J$. If any countable $L$ gave an infeasible successor, the chosen one would also do so. Thus $E,J$ work for every $L$. Likewise the $Z$ chosen by rule~1 fails to witness a violation, so no such $Z$ exists.
\end{proof}

\begin{lemma}[Simultaneous selection]\label{sync}
Given a countable closed pair $M$, there are increasing closed pairs $N_t$ as above, with $L_t=(N_t)_P$, and a representative $a_i\in W_i$ for every feasible requirement $q_i=(j_i,k_i,W_i,H_i,S_i)$ internal to $M$, such that the sets $K(a_i)\setminus S_i$ are pairwise disjoint and disjoint from $M_T$, and
\begin{equation}
 x_{a_i}\in L_{j_i}\ (j_i\ne\top),\qquad
 B_t(a_i)\subseteq L_t\subseteq R_t^{a_i}\quad(t\in H_i).\label{eq:11}
\end{equation}
\end{lemma}
\begin{proof}
Index these requirements by distinct natural numbers $i$. Proceed through $s\in M_T\cup\{\top\}$ in the given well-order, processing the requirements at each stage in order of their indices. Requirement $i$ participates only at stages in $H_i\cup\{j_i\}$. Keep its current feasible successor, initially $q_i$. For each choice let $Z$ be the union of $M_T$ and all sets $E$ chosen previously, including earlier choices at the present stage. This set is countable.

If $s\in H_i$, then $s$ is the least remaining tag for this requirement. By feasibility choose $E_{s,i},J_{s,i}$ so that every countable $L$ yields a feasible successor. If $s=j_i$, no tags remain to be compared. Use \eqref{eq:8} to select $a_i$ from the current set of columns. Writing $S'$ for the current set of accounted-for tags, take
\[
 E_{s,i}=K(a_i)\setminus S',\qquad J_{s,i}=\{x_{a_i}\}.
\]
Again $E_{s,i}\cap Z=\varnothing$. For nonparticipants take both sets empty.

At an ordinary stage $t\in M_T$, after all choices at that stage, put
\[
 N_t=\cl\left(M_T\cup\bigcup_{s\le t,i}E_{s,i},\
                   M_P\cup\bigcup_{s\le t,i}J_{s,i}\right),\qquad L_t=(N_t)_P.
\]
For each requirement comparing index sets at this stage, substitute $L=L_t$ in \eqref{eq:9} and pass to the successor. It may no longer be internal to $M$, but it remains feasible. Thus the recursion never needs an index set before it has been determined.

Monotonicity of closure makes the $N_t$ increasing. Each $K(a_i)\setminus S_i$ is contained in the union of the sets $E_{s,i}$ chosen for that requirement, which proves disjointness. The second assertion in \eqref{eq:11} follows from \eqref{eq:9} and $J_{t,i}\subseteq L_t$. The first follows from the choice of $J_{j_i,i}$ at the final stage for $i$.
\end{proof}

\section{A common support and the proof of the theorem}\label{finish}
Fix a countable closed pair $M$ and take the representatives $a_i$ and sets $L_t$ from Lemma~\ref{sync}. We now choose a single column $b$ to which we can transfer the conditions of all the representatives.

For $t\in M_T$ prescribe $\sigma(b,t)=*$ and $P_t(b)=L_t$. For $t\in K(a_i)\setminus S_i$, prescribe the sign required by $g_{a_i}$, if any, and set $P_t(b)=R_t^{a_i}$ when $t\in K_{g_{a_i}}$. By Lemma~\ref{sync} these extra tags are disjoint across representatives and avoid $M_T$. Signs and candidate sets can be chosen independently. Put
\[
 S_* = M_T\cup\bigcup_i K(a_i)\cup\bigcup_i\{[p]:p\in J_{g_{a_i}}\}.
\]
Since $S_*$ is countable, we can prescribe distinct natural numbers $m_{b,t}(r)$ for all $(t,r)\in S_*\times\N$. Fill in unspecified components arbitrarily. Lemma~\ref{code} gives a column $b$ realizing all the prescriptions.

Let $D$ be the union of the sets $D_t((b,n))$ for $t\in S_*$ and $n\in\N$, together with the sets $E(p,b)$ for $[p]\in S_*$. Since the test coding is injective, the zeroth entry for each tag is used by at most one test. The other entries correspond to distinct heights. By \eqref{eq:3} and the definition of $E(p,b)$,
\[
 \mu(D)\le\sum_{t\in S_*}\sum_{r\in\N}2^{-m_{b,t}(r)}
 \le\sum_{\ell=0}^{\infty}2^{-\ell}=2<\mu([0,3]).
\]
Let $C=\operatorname{supp}(\mu|_{D^c})$. Since $D$ is open and $\R$ has a countable base, $C\subseteq D^c$, $\mu(C)\ge1$, and every open set meeting $C$ meets it in a set of positive measure. Indeed, the complement of the support is a countable union of basic open sets of measure zero for the restricted measure.

\Hd{Constancy on the common support.}Fix $b,C$ as above and abbreviate $A_{(b,n)}$ to $A_n$. By \eqref{eq:2}, $A_n\cap C$ is dense in $C$ for every $n$, since each nonempty relatively open subset of $C$ is Borel and has positive measure. We prove by induction on $j\in M_T$ that
\begin{equation}
 R_j((b,n),s)=L_j\qquad (n\in\N,\ s\in A_n\cap C,\ j\in M_T).\label{eq:12}
\end{equation}
The induction also gives the transfer property needed at the last stage.

\begin{lemma}[Transfer between adjacent levels]\label{trans}
Let $j\in M_T\cup\{\top\}$ and assume \eqref{eq:12} for every earlier tag in $M_T$. Take $z\in A_{n+1}\cap C$. If $j=\top$, assume also that $((b,n+1),z)\in G_N$. Otherwise take $N=0$. Then there are a basic neighborhood $B$ of $z$ and a representative $a$ such that, for $k=(N,n,B)$,
\begin{equation}
 A_n\cap B\cap C\subseteq V_{j,k,a}((b,n)).\label{eq:13}
\end{equation}
If $j\in M_T$, we may require in addition that $x_a\in L_j$.
\end{lemma}
\begin{proof}
By Lemma~\ref{fill} and the observation following \eqref{eq:7}, choose $B$ containing $z$ for which $b$ is available. The previously chosen witness $z_b$ need not equal $z$. Put
\[
 S=K(b)\cap M_T,\qquad H=K_{g_b}\cap M_T.
\]
Let $\eta$ be the sign pattern of $g_b$ on $S$. By rule~3, $W_\eta\in M_T$, and $b\in W_\eta$. For $t\in H$, constancy in Definition~\ref{prepared} and the inductive hypothesis give $R_t^b=R_t((b,n+1),z)=L_t$. Thus \eqref{eq:10} holds with the closed pair $M$ in the role of $N$. Lemma~\ref{reflect} makes $(j,k,W_\eta,H,S)$ feasible. Take its representative $a\in W_\eta$ from Lemma~\ref{sync}. For $j\in M_T$, the first part of \eqref{eq:11} gives $x_a\in L_j$.

Fix $s\in A_n\cap B\cap C$. We check the step from $(x_a,z_a)$ to $((b,n),s)$. For signed tests with codes in $S$, the representative and $b$ have the same sign pattern, $g_b$ is applicable on $B$, and the symbol $*$ leaves each test unchanged. For a signed test with code outside $S$, the code lies in $K(a)\setminus S$ and hence outside $M_T$. The prescribed sign makes the required side all of $\R$. The exceptional sets for the unsigned tests miss $C$.

Check the tags of $K_{g_a}$ in increasing order. If $t\in S$, membership of $a$ in $W_\eta$ gives $t\in H$. By \eqref{eq:11} and the inductive hypothesis,
\[
 B_t(a)\subseteq L_t=R_t((b,n),s)\subseteq R_t^a.
\]
If $t\notin S$, we have $P_t(b)=R_t^a$ and $s\notin D_t((b,n))$. The earlier constraints have already been checked, so preparedness gives $R_t((b,n),s)=R_t^a$. This verifies all of \eqref{eq:4}, and the choice of the representative yields \eqref{eq:13}.
\end{proof}

\begin{proof}[Inductive step for \eqref{eq:12}]
Fix $j\in M_T$ and $n\in\N$. Given $s_0\in A_n\cap C$, choose a real open neighborhood $U$ of $s_0$ with $R_j((b,n),\cdot)$ constant on $U\cap A_n$. By density choose $z\in A_{n+1}\cap C\cap U$. Lemma~\ref{trans} gives a neighborhood $B$ of $z$ and a representative $a$ with $x_a\in L_j=P_j(b)$. Since $z\in B\cap U\cap C$, density gives $s\in A_n\cap C\cap B\cap U$. By \eqref{eq:13},
\[
 s\in H_j(x_a,(b,n))\subseteq V_j((b,n)).
\]
As $C$ misses $D_j((b,n))$, \eqref{eq:6} gives $R_j((b,n),s)=P_j(b)=L_j$. Constancy on $A_n\cap U$ gives the same equality at $s_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Propositions~\ref{para} and~\ref{normal} give para-Lindelöfness and normality. We already have $|X|=c$ and a continuous injection $f:X\to\R$. It remains to prove \eqref{eq:1}. In the preceding induction we used density and local constancy. The indicator of $G_N$ need not be locally constant. Instead we will show that at level zero, for each $N$, the labels in $C$ missed by $G_N$ lie in a Borel null set.

For the same $b,C$ and for $N,n\in\N$, put
\[
 C_{N,n}=\overline{(A_n\cap C)\setminus G_N((b,n))}^{\,\R}\subseteq C.
\]
We claim that $\mu(C_{N,n}\setminus C_{N,n+1})=0$. Otherwise \eqref{eq:2} gives a label $z\in A_{n+1}\cap(C_{N,n}\setminus C_{N,n+1})$. Since $z\in C$ and $z\notin C_{N,n+1}$, the upper point $((b,n+1),z)$ belongs to $G_N$. We have proved \eqref{eq:12} at all ordinary stages in $M_T$, so Lemma~\ref{trans} applies at $j=\top$. It yields a neighborhood $B$ of $z$ with
\[
 A_n\cap B\cap C\subseteq G_N((b,n)).
\]
Thus $B$ misses the set whose closure defines $C_{N,n}$, contradicting $z\in C_{N,n}$.

Since $G_N$ contains level $N$, we have $C_{N,N}=\varnothing$. The claim gives $\mu(C_{N,0})=0$ by downward induction. Consequently
\[
 \mu\Bigl(C\setminus\bigcup_{N\in\N}C_{N,0}\Bigr)=\mu(C)>0.
\]
By \eqref{eq:2} this set contains a label $s\in A_0$. The point $((b,0),s)$ belongs to every $G_N$, proving \eqref{eq:1}. Hence $X$ is not countably paracompact.
\end{proof}

\Hd{Acknowledgments.}I thank \href{https://www.goldbach.tech/}{Our Goldbach Community} for providing a platform for research, verification and public archiving, the developers of Lean and Mathlib, and the contributors to \href{https://github.com/google-deepmind/formal-conjectures/blob/3bc39c3ca064f803f3c959ece04039846e6b3b33/FormalConjectures/Books/OpenProblemsInTopologyII/Chapter27.lean}{Formal Conjectures} for recording the problems. I also thank David R. MacIver and the contributors to \emph{Topology by Example} for their formalizations of \href{https://topologybyexample.com/lean/Spaces/BaloghLayers.html}{Balogh's layers} and the \href{https://topologybyexample.com/lean/Theorems/BaloghSymmetricDiagonal.html}{diagonal argument}.

\Hd{Use of AI.}OpenAI Codex assisted with the mathematical research, the Lean formalization and the preparation of this manuscript.

\pdfbookmark[1]{References}{bibliography}


\begin{thebibliography}{9}
\bibitem{r1}\hypertarget{ref1}{}C. H. Dowker. \href{https://doi.org/10.4153/CJM-1951-026-2}{On countably paracompact spaces}. \emph{Canad. J. Math.} \textbf{3} (1951), 219--224.
\bibitem{r2}\hypertarget{ref2}{}M. E. Rudin. \href{https://doi.org/10.4064/fm-73-2-179-186}{A normal space $X$ for which $X\times I$ is not normal}. \emph{Fund. Math.} \textbf{73} (1971), 179--186.
\bibitem{r3}\hypertarget{ref3}{}Z. Balogh. \href{https://doi.org/10.1090/S0002-9939-96-03610-6}{A small Dowker space in ZFC}. \emph{Proc. Amer. Math. Soc.} \textbf{124} (1996), 2555--2560.
\bibitem{r4}\hypertarget{ref4}{}I. Juhász, K. Kunen and M. E. Rudin. \href{https://doi.org/10.4153/CJM-1976-098-8}{Two more hereditarily separable non-Lindelöf spaces}. \emph{Canad. J. Math.} \textbf{28} (1976), 998--1005, §2.
\bibitem{r5}\hypertarget{ref5}{}P. J. Nyikos. \href{https://people.math.sc.edu/nyikos/ClassicII.pdf}{Classic problems---25 years later (Part 2)}. \emph{Topology Proc.} \textbf{27} (2003), 365--378. See Classic Problem VII and the note added in proof, p.~375 (\href{https://people.math.sc.edu/nyikos/ClassicII.pdf\#page=9}{author's version, p.~9}).
\bibitem{r6}\hypertarget{ref6}{}P. Nyikos. \href{https://people.math.sc.edu/nyikos/zoli3.pdf}{Some screenable, $\sigma$-relatively discrete Dowker spaces}. Author's manuscript, \href{https://people.math.sc.edu/nyikos/zoli3.pdf\#page=25}{discussion of Problem~6, p.~25}.
\bibitem{r7}\hypertarget{ref7}{}P. J. Szeptycki. \href{https://doi.org/10.1016/B978-044452208-5/50027-2}{Small Dowker spaces}. In E. Pearl (ed.), \emph{Open Problems in Topology II}, Elsevier, 2007, Ch.~27, 233--239. \href{https://topologybyexample.com/problems/tbe-op-0556.html}{Problem 6 (492)}, \href{https://topologybyexample.com/problems/tbe-op-0379.html}{Problem 16 (502)}.
\bibitem{r8}\hypertarget{ref8}{}S. Watson. \wat{42}{Problems I wish I could solve}. In J. van Mill and G. M. Reed (eds.), \emph{Open Problems in Topology}, North-Holland, 1990, Ch.~4, §7, \wat{56}{p.~52} and \wat{57}{p.~53}.
\end{thebibliography}
\end{document}